\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=28mm,vmargin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Measurement Cost of Entanglement Entropy from Particle Counting},pdfauthor={Giedrius Keraitis},pdfkeywords={entanglement entropy, full counting statistics, free fermions, Hubbard dimers, moment matching, minimax estimation, sample complexity}}
\usepackage{array}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\EE}{\mathbb E}
\newcommand{\dd}{\mathrm d}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\R}{\mathbb R}
\newcommand{\PB}{\mathrm{PB}}
\newcommand{\HC}{H_{\mathrm C}}
\newcommand{\HS}{H_{\mathrm S,t}}
\allowdisplaybreaks[2]
\title{The Measurement Cost of Entanglement Entropy from Particle Counting}
\author{Giedrius Keraitis\\ \small Independent researcher}
\date{Preprint, version 2.0 --- 24 December 2026\\ DOI (all versions): \href{https://doi.org/10.5281/zenodo.24984214}{10.5281/zenodo.24984214}\\ \small Extends version 1.0, \emph{Sharp Limits of Entanglement Reconstruction from Finite Counting Statistics in Connected Isospectral Fermion Hamiltonians}, \href{https://doi.org/10.5281/zenodo.24984215}{doi:10.5281/zenodo.24984215}}
\begin{document}
\maketitle
\begin{abstract}
For free fermions the distribution of the particle number in a subsystem determines its entanglement entropy, and a few cumulants are commonly used to estimate it. We determine what this costs in measurements. For $M$ modes and $N$ independent counts, the worst-case error per mode descends a staircase: for $M^{2k-2}\ll N\ll M^{2k}$ it tends to $E_{2k}(h)$, the error of best uniform approximation of the binary entropy by polynomials of degree $2k$, for every estimator. Each further useful cumulant thus costs a factor $M^2$. An analogous staircase holds for arrays of mutually uncorrelated clusters with arbitrary interactions inside each cluster and states from a known compact convex family. Its levels are the errors of best approximation of the cluster entropy by the first cumulants, and each further useful cumulant costs a factor $M$ in general. For half-filled Hubbard dimers cut through their bonds the odd cumulants carry no information, the factor is again $M^2$, and we give the steps explicitly. For general interacting states total counts carry essentially no information on the entropy in the worst case. A concrete pair shows that the obstruction is not confined to engineered spectra: a Chern insulator and a stack of trivial Su--Schrieffer--Heeger chains can have exactly equal first three cumulants while their entropies differ by at least $14\,\%$, on every torus of even width and length at least 12; telling them apart by counting takes a number of measurements proportional to the square of the cut length. The staircase is caused by discarding positions. If uncorrelated blocks of $B$ modes are counted separately, it becomes that of a system of size $B$ observed $NM/B$ times. The exact-data results of version 1.0 are retained with proofs.
\end{abstract}
\noindent\textbf{Keywords:} entanglement entropy; full counting statistics; free fermions; Hubbard dimers; moment matching; minimax estimation; sample complexity.

\section{Introduction}
Counting particles in a region is one of the few ways to access entanglement in a many-body system. For number-conserving free fermions the link is exact: the full distribution of the particle number in a subsystem determines the spectrum of the restricted correlation matrix and hence the entanglement entropy \cite{Klich,Song11,Song12,CMV}. In practice one measures a few cumulants and uses a truncated series. Two errors arise. One is deterministic: finitely many cumulants do not fix the entropy. The other is statistical: cumulants are estimated from finitely many counts. Version~1.0 of this paper determined the first error sharply for exact cumulants. Here we treat both together and ask how many counts are needed.

\paragraph{Results.} Let $E_m(h)$ be the error of best uniform approximation of the binary entropy $h$ on $[0,1]$ by polynomials of degree at most $m$.
\begin{enumerate}
\item \emph{Staircase} (Theorem~\ref{th:stair}, Corollary~\ref{co:cost}). For $M$ modes and $N$ counts the minimax error per mode tends to $E_{2k}(h)$ throughout the window $M^{2k-2}\ll N\ll M^{2k}$. Accuracy $\varepsilon$ between $E_{2k+2}(h)$ and $E_{2k}(h)$ costs $\Theta_\varepsilon(M^{2k})$ counts.
\item \emph{Interacting clusters} (Theorem~\ref{th:cluster}). The same mechanism gives a staircase for arrays of uncorrelated clusters with arbitrary interactions inside each cluster and states from a known compact convex family. Accuracy between consecutive levels $e_{m+1}<e_m$ costs $\Theta(M^{m-1})$ counts. For Hubbard dimers the steps are best approximation errors of $h$ on a subinterval (Corollary~\ref{co:hubbard}). For general interacting states the staircase is replaced by a wall (Proposition~\ref{pr:wall}).
\item \emph{Two standard models} (Theorem~\ref{th:pair}, Corollary~\ref{co:pair}). A Chern insulator and a stack of trivial Su--Schrieffer--Heeger (SSH) chains have equal $\kappa_1,\kappa_2,\kappa_3$ and entropies that differ by at least $14\,\%$, for all system sizes from $12\times12$ on with even width. The proof is computer-assisted.
\item \emph{Resolution} (Theorem~\ref{th:resolution}, Corollary~\ref{co:resolution}). Keeping separate counts for uncorrelated blocks of $M^\beta$ modes removes the $k$-th step from the scaling exactly when $\beta<1/(2k+1)$.
\item \emph{Exact data} (Theorems~\ref{th:sharp}--\ref{th:order}, Appendices~\ref{app:est} and~\ref{app:conn}), from version~1.0: the ambiguity of finite spectra, the threshold $m\ge M$ for exact recovery, optimal polynomial estimators, and a class of connected local Hamiltonians that realizes the extremal spectra.
\end{enumerate}

\paragraph{Relation to earlier work.} That moment matching and best polynomial approximation are dual, and that this duality governs the estimation of entropies, is well known in statistics \cite{WuYang,Jiao}. There the data are samples from the distribution whose entropy is sought. Here the data are sums of independent variables, and the unknown is the collection of their parameters. The distribution of such sums can be learned with few samples \cite{DDS}, but recovering the individual parameters to accuracy $\varepsilon$ requires $2^{\Omega(1/\varepsilon)}$ samples \cite{DKS}. Closeness of two Poisson binomial laws with matching moments was quantified in \cite{DP,DKS}. If all parameters lie in $[0,\frac12]$ and the first $d$ power sums agree, the total variation distance is at most $13(d+1)^{1/4}2^{-(d+1)/2}$ \cite[Theorem~3]{DP}, whatever the variance. The bound of \cite[Lemma~8]{DKS} improves with the variance $V$. For parameters in $[0,\frac12]$ with a fixed number $m$ of matched power sums it implies a total variation distance of order $V^{-(m-1)/2}$ up to logarithms. That matched moments and large variance make such laws close at this polynomial rate is therefore not new. Lemma~\ref{le:close} differs in two respects that we need. It has no restriction to one side of $\frac12$; in \cite{DKS} the parameters above $\frac12$ enter through $1-p$ in a condition that equality of the cumulants does not imply, and extremal spectra lie on both sides. And it bounds the squared Hellinger distance, without logarithms, which yields the correct power of $N$ for repeated measurements. For Poisson multinomial laws, closeness under approximately matching parameter moments is shown in \cite{PMD}, and the learning of sums of independent integer variables is studied in \cite{SIIRV}. When every parameter is observed separately, the problem becomes that of learning a population of parameters \cite{TKV,VKVK}. For the binary entropy averaged over such a population, with each parameter observed at most $m$ times, the same levels $E_m(h)$ bound the attainable accuracy \cite{Hernandez}. The moments there come from repeated observation of each parameter. Here only the sum over all parameters is seen, and the question is how many counts each moment costs. For fermionic Gaussian states, copy counts for entropy estimation near the maximally mixed state with general single-copy and joint measurements were determined in \cite{Rubin}; those experiments record far more than the total number. Bounds between the entanglement entropy and the entropy of the number distribution for free fermions are given in \cite{KUSF}.

\paragraph{What the staircase does not say.} It limits total counting, not the states. It is a worst-case statement over spectra. States with special structure can be much easier; for critical chains, for instance, the known proportionality of entropy and variance makes the second cumulant sufficient at leading order \cite{Klich,Song12}.

\section{Setting and information model}
Let the global state be a pure gauge-invariant quasifree state (a number-conserving Slater state). For a subsystem with $M$ one-particle modes, let $C$ denote its restricted one-particle correlation matrix, with spectrum $\lambda=(\lambda_1,\ldots,\lambda_M)\in[0,1]^M$. We use natural logarithms and the convention $0\log0=0$. Define
\begin{equation}
 h(x)=-x\log x-(1-x)\log(1-x),\qquad S(\lambda)=\sum_{i=1}^M h(\lambda_i).
\end{equation}
Global purity ensures that this reduced entropy is bipartite entanglement entropy. Diagonalizing $C$ yields independent Bernoulli factors, giving the cumulant generating function
\begin{equation}
 K(t)=\log\mathbb E e^{tN_A}=\sum_{i=1}^M\log(1+\lambda_i(e^t-1)).
\end{equation}
Thus $\kappa_r=K^{(r)}(0)=\sum_i P_r(\lambda_i)$, where $P_1(x)=x$ and $P_{r+1}(x)=x(1-x)P_r'(x)$. The recurrence follows from exponential tilting of a Bernoulli variable. Each $P_r$ has degree $r$, leading coefficient $(-1)^{r-1}(r-1)!$, and zero constant term. Consequently the first $m$ cumulants are equivalent to the first $m$ power sums. Equal known cardinality supplies moment zero. These statements include eigenvalues 0 and 1.

For positive integers $m,M$ set
\begin{align}
 E_m(h)&=\inf_{\deg p\le m}\|h-p\|_{\infty,[0,1]},\quad A_m=2E_m(h),\\
 D_m(M)&=\max\left\{|S(\lambda)-S(\mu)|:\lambda,\mu\in[0,1]^M,\right.\notag\\[-2pt]
 &\hspace{36mm}\left.\sum_i\lambda_i^r=\sum_i\mu_i^r\ (1\le r\le m)\right\}.\label{defD}
\end{align}
The constraint set is nonempty and compact, so the maximum exists. This is an exact-data ambiguity, not an uncertainty relation for noncommuting observables. Every spectrum is realizable by a pure number-conserving Slater state on $2M$ modes, as the dimer construction in Section~\ref{sec:physical} shows.

\section{Exact cumulants: sharp ambiguity}
This section and the next contain results of version~1.0 for exactly known cumulants.
\begin{theorem}[Integer-multiplicity realization]\label{th:sharp}
For each fixed $m\ge1$ there is $C_m<\infty$ such that, for every $M\ge1$,
\begin{equation}\label{sharp}
 0\le 2ME_m(h)-D_m(M)\le \frac{C_m}{M}.
\end{equation}
In particular, $\lim_{M\to\infty}D_m(M)/M=A_m$. No uniformity of $C_m$ in $m$ is claimed.
\end{theorem}
\begin{proof}
For any polynomial of degree at most $m$, the two polynomial sums in \eqref{defD} agree. The triangle inequality gives $D_m(M)\le2M\|h-p\|_\infty$ and hence the upper bound.

Write $p^*$ for the best uniform approximant and $r=h-p^*$, $E=E_m(h)>0$. Chebyshev alternation provides $m+2$ distinct nodes $0\le x_0<\cdots<x_{m+1}\le1$ at which $r(x_j)$ alternates between $E$ and $-E$. Let
\[
 b_j=\left(\prod_{i\ne j}(x_j-x_i)\right)^{-1}.
\]
Lagrange interpolation gives $\sum_j b_j x_j^k=0$ for $0\le k\le m$ by comparing the coefficients of degree $m+1$. The signs alternate, so a common scaling and sign produce weights $w_j$ with positive mass one, negative mass minus one, and $\operatorname{sign}(w_j)=\operatorname{sign}(r(x_j))$. In particular $\sum_j w_jh(x_j)=2E$. This is the classical extremal signed-measure construction.

For sufficiently large $M$, round $M|w_j|$ separately in each sign group by floors and distribute the remaining units so that the positive and negative integer counts each sum to $M$. Write the signed counts as $c_j$ and $u_j=c_j/M$. Then $u_j-w_j=O_m(M^{-1})$, and all signs are retained. The zeroth moment already cancels exactly. Hold $z_0=x_0$ and $z_{m+1}=x_{m+1}$ fixed, and solve
\[
 \Phi_k(u,z)=\sum_{j=0}^{m+1}u_j z_j^k=0,\qquad 1\le k\le m,
\]
for the $m$ strictly interior nodes. At the original weights and nodes the Jacobian in these variables has entries $k w_j x_j^{k-1}$. Its determinant is
\[
 m!\left(\prod_{j=1}^m w_j\right)\prod_{1\le i<j\le m}(x_j-x_i)\ne0.
\]
The implicit function theorem supplies distinct corrected nodes $z_j=x_j+O_m(M^{-1})$ in compact subintervals of $(0,1)$. Their first $m$ moments cancel exactly. Replicating $z_j$ with multiplicities $|c_j|$ constructs two actual $M$-mode spectra.

The key second-order improvement is to evaluate the residual, not the entropy alone. At each moved interior alternation node $r'(x_j)=0$. Smoothness there gives $r(z_j)-r(x_j)=O_m(M^{-2})$. The outer nodes do not move, so no endpoint differentiability is needed. By exact polynomial cancellation and $\sum_j|c_j|=2M$,
\begin{align*}
 2ME-\sum_j c_j h(z_j)
 &=\sum_j c_j\bigl(r(x_j)-r(z_j)\bigr)\\
 &=O_m(M^{-1}).
\end{align*}
The signed sum is positive for large $M$, and the absolute maximum is at least this value. This proves \eqref{sharp} for sufficiently large $M$; finitely many remaining positive integers are absorbed into $C_m$.
\end{proof}

An exact rational alternative is to choose distinct rational approximations to the alternation nodes and recompute barycentric weights. Clearing their denominators gives equal integer multiplicities and exact moment cancellation. This produces arbitrarily accurate normalized witnesses but may require very large common denominators. The implicit-function argument instead covers every sufficiently large integer $M$.

\begin{theorem}[Exact recovery and minimax risk]\label{th:threshold}
For all positive integers $m,M$, $D_m(M)=0$ if and only if $m\ge M$. If the first $m$ cumulants and $M$ are known exactly, the minimum worst absolute entropy estimation error over all estimators equals
\begin{equation}\label{risk}
 \mathcal R_m(M)=\frac{D_m(M)}2=ME_m(h)+O_m(M^{-1}).
\end{equation}
\end{theorem}
\begin{proof}
If $m\ge M$, Newton identities recover all elementary symmetric polynomials from the first $M$ power sums, and hence the characteristic polynomial and its roots with multiplicity. For $m<M$, take distinct $x_i\in(0,1/2)$ and let $P(z)=\prod_i(z-x_i)$. A sufficiently small real perturbation $P_\eta=P+\eta$ preserves $M$ distinct real interior roots $x_i(\eta)$ and all elementary symmetric polynomials except the last. The first $M-1$ power sums are unchanged. At $\eta=0$,
\[
 \frac{\dd}{\dd\eta}\sum_i h(x_i(\eta))=-\sum_i\frac{h'(x_i)}{P'(x_i)}=-h'[x_1,\ldots,x_M].
\]
The divided difference is nonzero: for $M\ge2$,
\[
 h^{(M)}(x)=(M-2)!\left[\frac{(-1)^{M-1}}{x^{M-1}}-\frac{1}{(1-x)^{M-1}}\right]
\]
has a fixed nonzero sign on $(0,1/2)$. The divided-difference mean value theorem proves that the entropy changes. Thus $D_m(M)>0$.

For a fixed attainable data vector, the compatible spectra form a compact fiber. Its minimum and maximum entropies exist. No estimator can improve on half their difference, and their midpoint attains that error. On the compact image of the continuous cumulant map the maximum entropy is upper semicontinuous and the minimum lower semicontinuous, by subsequence extraction. Hence the midpoint is Borel measurable. Maximizing over the data fibers proves the first equality in \eqref{risk}; the second follows from Theorem~\ref{th:sharp}.
\end{proof}

\section{Dependence on cumulant order}
\begin{theorem}[Sharp order and classical constant]\label{th:order}
For $k\ge0$, $A_{2k+1}=A_{2k}$ (with $A_0=2E_0(h)$). For $m\to\infty$,
\begin{equation}\label{ord}
 A_m=\Theta(m^{-2}),\qquad \lim_{m\to\infty}m^2 A_m=\nu_1(2),
\end{equation}
where $\nu_1(2)$ is the classical Ibragimov constant for uniform approximation of $t^2\log|t|$ on $[-1,1]$. The order statement has a direct proof below; the exact limit uses the classical approximation theorem as stated in \cite[Lemma 18]{Jiao}.
\end{theorem}
\begin{proof}
Symmetrization under $x\mapsto1-x$ does not increase the approximation error. A symmetric polynomial of degree $m$ is a polynomial of degree $k=\lfloor m/2\rfloor$ in $y=4x(1-x)$. Thus $E_m(h)=E_k(H)$ for $H(y)=h((1-\sqrt{1-y})/2)$, proving the parity assertion.

For $t=2x-1$ the absolutely convergent Chebyshev expansion is
\begin{equation}\label{cheb}
 h((1+t)/2)=2\log2-1-\sum_{j\ge1}\frac{T_{2j}(t)}{j(4j^2-1)}.
\end{equation}
For example, the Fourier expansion $\log(2\sin(\phi/2))=-\sum_{j\ge1}\cos(j\phi)/j$ in $L^1$, and its cosine counterpart, applied to $t=\cos\theta$, give the coefficient $-2/[\ell(\ell^2-1)]$ at each positive even frequency $\ell$ and zero odd coefficients. The constant follows by integrating the same series. Absolute convergence and continuity establish equality also at the endpoints. Truncation yields $A_m\le1/(3k^2)$ for $k\ge1$, using $4j^2-1\ge3j^2$ and an integral bound for $\sum_{j>k}j^{-3}$.

For a self-contained reverse bound, let $F_m$ be the Fej\'er kernel with Fourier coefficients $(1-|\ell|/m)_+$ and normalized integral one under $\dd\theta/(2\pi)$. On even continuous periodic functions define the functional
\[
 \Lambda(g)=\frac1{2\pi}\int_{-\pi}^{\pi}g(\theta)\cos((2m+2)\theta)F_m(\theta)\dd\theta.
\]
Its norm is at most one by nonnegativity of $F_m$. It annihilates all cosines of frequency at most $m$. Its values on positive cosines are nonnegative, with weights bounded below by a positive constant for frequencies within $m/2$ of $2m+2$. For sufficiently large $m$ this band contains at least $c m$ even frequencies, whose coefficients in \eqref{cheb} all have the same negative sign and magnitude at least $c' m^{-3}$. Thus $|\Lambda(h((1+\cos\theta)/2))|\ge c''m^{-2}$, proving $E_m(h)\ge c''m^{-2}$.

For the exact constant, set $f(y)=-y\log y$. In the shifted basis $T_j(2y-1)$ the coefficients of $H$ and $f$ for $j\ge2$ are respectively
\[
 \frac{(-1)^{j+1}}{j(4j^2-1)},\qquad \frac{(-1)^{j+1}}{j(j^2-1)}.
\]
The first follows from \eqref{cheb} by $T_{2j}(t)=(-1)^jT_j(2y-1)$, the second from the same logarithmic Fourier calculation. Their difference after scaling the latter by $1/4$ is $O(j^{-5})$. Consequently $E_k(H-f/4)=O(k^{-4})$. The triangle inequality in the quotient by polynomials gives $|E_k(H)-E_k(f)/4|\le O(k^{-4})$.

By Ibragimov's result \cite{Ibragimov}, in the normalization stated in \cite[Lemma 18, Eq.~(211)]{Jiao}, $k^2 E_k(f)\to\nu_1(2)/2$. Equivalently, symmetrizing $t^2\log|t|$ and putting $y=t^2$ gives
\[ E_{2k}(t^2\log|t|)_{[-1,1]}=E_k(f)/2. \]
Therefore $m^2\,2E_m(h)\to\nu_1(2)$ along both parities.
\end{proof}
The limit is defined symbolically; numerical literature and grid diagnostics suggest a value near $0.454$, not a certified rounded decimal. We use the normalized form of the classical statement given in \cite[Lemma 18]{Jiao}. The Fej\'er argument above is independent of it. For a normalized absolute tolerance $\epsilon$, order $O(\epsilon^{-1/2})$ suffices for uniform polynomial estimation, and this rate is necessary for arbitrary estimators in the limit $M\to\infty$ first. There is no claim of a uniform joint limit in $m,M$.

\section{The staircase}\label{sec:stair}
\subsection{Data and risk}
Consider $N$ independent preparations of the state. On each, only the total particle number $X$ of the subsystem is recorded. The records are independent with the Poisson binomial law $\PB(\lambda)$, the law of a sum of independent Bernoulli variables with parameters $\lambda_1,\dots,\lambda_M$. For known $M$ let
\[
 R_N(M)=\inf_{\widehat S}\sup_{\lambda\in[0,1]^M}\EE_\lambda|\widehat S(X_1,\dots,X_N)-S(\lambda)|,
\]
where the infimum is over all measurable estimators. Write $V(\lambda)=\sum_i\lambda_i(1-\lambda_i)$ for the variance of $X$. Constants $C_k,c_k>0$ depend only on the indices shown and may change from line to line.

\begin{theorem}[Staircase]\label{th:stair}
Fix $k\ge1$. There are $C_k$ and $M_k$ such that, for all $M,N\ge1$,
\begin{equation}\label{stairup}
 \frac{R_N(M)}M\le E_{2k}(h)+C_k\Bigl(\frac{M^{2k-2}}N\Bigr)^{1/2},
\end{equation}
and, for all $M\ge M_k$ and $N\ge1$,
\begin{equation}\label{stairlow}
 \frac{R_N(M)}M\ge\Bigl(E_{2k}(h)-\frac{C_k}{M^2}\Bigr)\Bigl(1-C_k\Bigl(\frac N{M^{2k}}\Bigr)^{1/2}\Bigr).
\end{equation}
Hence $R_N(M)/M\to E_{2k}(h)$ whenever $M\to\infty$, $N/M^{2k-2}\to\infty$ and $N/M^{2k}\to0$.
\end{theorem}

\begin{corollary}[Number of measurements]\label{co:cost}
Let $k\ge1$ and $E_{2k+2}(h)<\varepsilon<E_{2k}(h)$, and let $N^*(M,\varepsilon)$ be the least $N$ with $R_N(M)\le\varepsilon M$. Then $N^*(M,\varepsilon)=\Theta_\varepsilon(M^{2k})$ as $M\to\infty$. As $\varepsilon\to0$ after $M\to\infty$, the exponent is $(1+o(1))\sqrt{\nu_1(2)/(2\varepsilon)}$.
\end{corollary}
Numerically $E_2,E_4,E_6,E_8\approx0.0378,\,0.0123,\,0.0059,\,0.0034$ nats per mode.

\subsection{Three lemmas}
For $r\ge2$ the polynomial $P_r$ is divisible by $x(1-x)$, so $|\kappa_r|\le c_rV$. The central moment of order $2r$ is a sum over set partitions with all blocks of size at least two of products of cumulants, with between 1 and $r$ blocks. Hence
\begin{equation}\label{moments}
 \EE|X-\EE X|^{2r}\le C_r(V+V^r).
\end{equation}

\begin{lemma}[Unbiased cumulants]\label{le:kstat}
For $N\ge r$ let $k_r$ be Fisher's k-statistic, the symmetric unbiased estimator of $\kappa_r$. Then $\Var k_1=V/N$ and $\Var k_r\le C_r(V+V^r)/N$ for $r\ge2$.
\end{lemma}
\begin{proof}
$k_r$ is the U-statistic whose symmetric kernel $g_r(x_1,\dots,x_r)$ is the k-statistic for sample size $r$, a homogeneous polynomial of degree $r$. A symmetric estimator that is unbiased for all finitely supported laws is unique \cite{Halmos}. For $r\ge2$ the shifted kernel $g_r(x_1+c,\dots,x_r+c)$ is symmetric and unbiased for $\kappa_r$ as well, so $g_r$ is translation invariant. Therefore $|g_r(X_1,\dots,X_r)|\le C_r\sum_i|X_i-\EE X|^r$, and \eqref{moments} gives $\EE g_r^2\le C_r(V+V^r)$. Since $N\Var k_r$ is nonincreasing in $N$ \cite{Hoeffding}, $\Var k_r\le(r/N)\Var g_r$.
\end{proof}

\begin{lemma}[Entropy forces variance]\label{le:entvar}
$h(x)\le3\sqrt{x(1-x)}$, hence $S(\lambda)\le3\sqrt{M\,V(\lambda)}$.
\end{lemma}
\begin{proof}
Let $x\le\frac12$. Then $-x\log x\le(2/e)\sqrt x$ and $-(1-x)\log(1-x)\le x\le\sqrt x$. Since $\sqrt x\le\sqrt2\sqrt{x(1-x)}$ and $\sqrt2(1+2/e)<3$, the first claim follows. Apply the Cauchy--Schwarz inequality.
\end{proof}

Write $\mathcal H^2(P,Q)=\sum_n(\sqrt{P(n)}-\sqrt{Q(n)})^2$.
\begin{lemma}[Indistinguishability]\label{le:close}
Fix $m\ge2$. Let $\lambda,\mu$ be finite spectra in $[0,1]$, of possibly different lengths, whose first $m$ cumulants agree, and let $V\ge1$ be their common variance. Then
\[
 \mathcal H^2(\PB(\lambda),\PB(\mu))\le C_mV^{1-m}.
\]
\end{lemma}
\begin{proof}
Since $\mathcal H^2\le2$ we may take $V\ge V_m$ for a suitable constant. Let $P,Q$ be the laws, $a$ their common mean, $F(z)=\EE_Pe^{zX}$ and $G(z)=\EE_Qe^{zX}$.

\emph{Step 1.} Put $f_x(z)=\log(1+x(e^z-1))$ with $f_x(0)=0$. For $x\in[0,1]$ and $|z|\le2$ the argument of the logarithm does not vanish, because a zero forces $e^z\le0$ and thus $|z|\ge\pi$. The quotient $(f_x(z)-xz)/(x(1-x))$ extends continuously to $x=0$, with value $e^z-1-z$, and by $f_x(z)=z+f_{1-x}(-z)$ also to $x=1$. It is bounded by an absolute constant $K$. Cauchy's estimate gives $|P_r(x)|/r!\le Kx(1-x)2^{-r}$ for $r\ge2$. As the first $m$ cumulants cancel,
\begin{equation}\label{Lbound}
 L(z)=\log F(z)-\log G(z)\quad\text{satisfies}\quad|L(z)|\le C_mV|z|^{m+1}\qquad(|z|\le1).
\end{equation}

\emph{Step 2.} For real $|\theta|\le\frac14$ let $Q_\theta(n)=e^{\theta n}Q(n)/G(\theta)$, the Poisson binomial law with parameters $x_\theta=xe^\theta/(1+x(e^\theta-1))$. From $x_\theta(1-x_\theta)=x(1-x)e^\theta/(1+x(e^\theta-1))^2$ its variance satisfies $e^{-|\theta|}V\le V_\theta\le e^{|\theta|}V$, and likewise for $P$. From $|1+x(e^{it}-1)|^2=1-2x(1-x)(1-\cos t)$ and $1-\cos t\ge2t^2/\pi^2$ on $[-\pi,\pi]$,
\begin{equation}\label{decay}
 |F(\theta+it)|\le F(\theta)e^{-cVt^2},\qquad|G(\theta+it)|\le G(\theta)e^{-cVt^2}\qquad(|t|\le\pi).
\end{equation}

\emph{Step 3.} Consider integers $n$ with $|n-a|\le V^{2/3}$. For $V\ge V_m$ there is a unique $\theta_n\in[-\frac14,\frac14]$ for which $Q_{\theta_n}$ has mean $n$, and $|\theta_n|\le2|n-a|/V\le2V^{-1/3}$. By \eqref{Lbound} and $m\ge2$, $|L(\theta_n)|\le C_m$, so $F(\theta_n)\le C_mG(\theta_n)$. A finite tilt has mean $n$ and positive variance, so $Q(n)>0$. A Poisson binomial law with integer mean has its mode there \cite{Darroch}, and Chebyshev's inequality puts mass at least $\frac34$ on at most $4\sqrt{V_\theta}+1$ integers. Hence $Q(n)\ge cV^{-1/2}G(\theta_n)e^{-\theta_nn}$. For the difference, shift the contour in the inversion formula, which is allowed because the integrand has period $2\pi i$:
\[
 P(n)-Q(n)=\frac1{2\pi}\int_{-\pi}^{\pi}(F-G)(\theta_n+it)\,e^{-n(\theta_n+it)}\dd t .
\]
For $|t|\le\frac12$ use $|e^u-e^v|\le|u-v|\max(|e^u|,|e^v|)$ with \eqref{Lbound} and \eqref{decay}; for larger $|t|$ use \eqref{decay} alone. Dividing by the lower bound for $Q(n)$,
\begin{equation}\label{pointwise}
 \frac{|P(n)-Q(n)|}{Q(n)}\le C_mV\Bigl(\frac{|n-a|^{m+1}}{V^{m+1}}+V^{-(m+1)/2}\Bigr)+C_mV^{1/2}e^{-cV}.
\end{equation}

\emph{Step 4.} In the window use $(\sqrt P-\sqrt Q)^2\le(P-Q)^2/Q$, outside it $(\sqrt P-\sqrt Q)^2\le P+Q$. By \eqref{pointwise} and \eqref{moments} the window contributes at most $C_mV^2(V^{-2(m+1)}\EE_Q|X-a|^{2(m+1)}+V^{-(m+1)})+C_mVe^{-2cV}\le C_mV^{1-m}$. By Bernstein's inequality the outside contributes at most $4e^{-cV^{1/3}}$.
\end{proof}

\subsection{Proofs}
\begin{proof}[Proof of Theorem~\ref{th:stair}]
\emph{Upper bound.} If $N<2k$ the constant estimator $\frac12M\log2$ suffices for large $C_k$. Let $N\ge2k$. The best approximant $p^*$ of degree at most $2k$ is symmetric under $x\mapsto1-x$. Symmetric polynomials of degree at most $2k$ are spanned by $1,P_2,P_4,\dots,P_{2k}$, because $P_r(1-x)=(-1)^rP_r(x)$ for $r\ge2$. Write $p^*=b_0+\sum b_rP_r$ over even $r\le2k$ and take $\widehat S=Mb_0+\sum b_rk_r$. Its bias is $|\sum_i(p^*-h)(\lambda_i)|\le ME_{2k}(h)$. As $V\le M/4$, Lemma~\ref{le:kstat} bounds its standard deviation by $C_k(M^{2k}/N)^{1/2}$.

\emph{Lower bound.} Put $m=2k+1$. By Theorem~\ref{th:sharp} and $E_{2k+1}(h)=E_{2k}(h)$ there are $\lambda,\mu\in[0,1]^M$ with equal first $m$ cumulants and $\Delta=S(\lambda)-S(\mu)\ge2ME_{2k}(h)-C_k/M$. Choose $M_k$ after $C_k$ so large that $M_k^2\ge C_k/E_{2k}(h)$ and $M_kE_{2k}(h)^2\ge9$. For $M\ge M_k$ then $S(\lambda)\ge ME_{2k}(h)$, and Lemma~\ref{le:entvar} gives $V(\mu)=V(\lambda)\ge ME_{2k}(h)^2/9\ge1$. By Lemma~\ref{le:close}, $\mathcal H^2\le C_kM^{-2k}$ for one count. For $N$ independent counts $\mathcal H^2$ is at most $N$ times larger, and the total variation distance is at most $\mathcal H$. The two-point inequality
\begin{equation}\label{twopoint}
 \max_{\lambda,\mu}\EE|\widehat S-S|\ge\frac\Delta2\bigl(1-\mathrm{TV}(P^{\otimes N},Q^{\otimes N})\bigr)
\end{equation}
gives \eqref{stairlow}.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{co:cost}]
First, $E_{2k+2}(h)<E_{2k}(h)$: otherwise the best degree-$k$ polynomial for the function $H$ of Theorem~\ref{th:order} would be best in degree $k+1$, and its error would alternate at $k+3$ points, whereas it has at most $k$ interior stationary points (proof of Theorem~\ref{th:lower}). If $N\le cM^{2k}$ with small $c$, \eqref{stairlow} gives $R_N(M)>\varepsilon M$ for large $M$. By \eqref{stairup} with $k+1$ in place of $k$, $N=C_\varepsilon M^{2k}$ suffices. The exponent follows from $E_{2k}(h)\sim\nu_1(2)/(8k^2)$, Theorem~\ref{th:order}; at the excluded values $\varepsilon=E_{2k}(h)$ we do not know whether $\log N^*/\log M$ converges, but by monotonicity its lower and upper limits lie between $2k-2$ and $2k$ and have the same asymptotics.
\end{proof}

\subsection{Imperfect detection}\label{sec:loss}
Independent loss with efficiency $\eta$ replaces $\lambda_i$ by $\eta\lambda_i$. If $\eta\in(0,1]$ is known, Theorem~\ref{th:stair} holds with the same levels and powers and with constants and $M_k$ depending on $k$ and $\eta$. For the upper bound write $p^*(x)=b_0+\sum_{r=1}^{2k}b_r(\eta)P_r(\eta x)$. For the lower bound the power sums of $\eta\lambda$ and $\eta\mu$ still agree to order $m$, and $\sum\eta\lambda_i(1-\eta\lambda_i)\ge\eta V(\lambda)$.

If only $\eta\in[\eta_0,1]$ with $\eta_0\le\frac12$ is known, the spectrum with all $\lambda_i=1$ and $\eta=\frac12$ and the spectrum with all $\lambda_i=\frac12$ and $\eta=1$ give the same law of $X$, with entropies $0$ and $M\log2$. The minimax risk is then $\frac12M\log2$ for every $N$, which a constant attains. Under this hypothesis uncalibrated counts have no worst-case value.

\section{Interacting clusters}\label{sec:cluster}
For interacting states the number distribution does not determine the entropy \cite{Song12}. We separate two situations: a wall for general states, and a staircase for arrays of clusters.
\begin{proposition}[Wall]\label{pr:wall}
Let $A$ and its complement have $M$ modes each, and consider all pure number-conserving states with exactly $M$ particles. For every $N$, the minimax error for $S$ from $N$ total counts in $A$ is at least $\frac12\log\binom M{\lfloor M/2\rfloor}=\frac12M\log2-O(\log M)$, while a constant achieves $\frac12M\log2$.
\end{proposition}
\begin{proof}
Let $j=\lfloor M/2\rfloor$. Take a product of a configuration with $j$ particles in $A$ and one with $M-j$ outside, and a maximally entangled state between the $\binom Mj$ configurations with $j$ particles in $A$ and equally many configurations with $M-j$ particles outside. In both the count in $A$ equals $j$ with certainty. The entropies are $0$ and $\log\binom Mj$. The upper bound uses $0\le S\le M\log2$.
\end{proof}
So the staircase is not a property of all states. It is also not restricted to free fermions.

\paragraph{Clusters.} Consider $M$ clusters. Cluster $j$ consists of a part $A_j$ inside the subsystem and a part $B_j$ outside, both finite dimensional, in a pure number-conserving state with arbitrary interactions between its constituents. Different clusters are uncorrelated. Suppose that the possible cluster states are labelled by $\vartheta$ in a compact set $\Theta$. Let $p_\vartheta$ be the law of the particle number in $A_j$, supported on $\{0,\dots,q\}$, with cumulants $\kappa_r(\vartheta)$, and let $s(\vartheta)$ be the entropy. The records are $N$ independent totals $X=\sum_jX_j$, the labels $\vartheta_1,\dots,\vartheta_M$ are unknown, and $R^\Theta_N(M)$ denotes the minimax mean absolute error for $\sum_js(\vartheta_j)$. The relevant approximation error is
\[
 e_m=e_m(\Theta)=\inf_{a\in\R^{m+1}}\ \sup_{\vartheta\in\Theta}\Bigl|s(\vartheta)-a_0-\sum_{r=1}^ma_r\kappa_r(\vartheta)\Bigr|.
\]
\begin{theorem}[Staircase for clusters]\label{th:cluster}
Let $\Theta$ be a compact convex set with nonempty interior in some $\R^p$. Let $s$ and $\vartheta\mapsto p_\vartheta$ be continuous on $\Theta$, and $p_\vartheta$ continuously differentiable in the interior. Suppose that $p_{\vartheta_*}(n)\,p_{\vartheta_*}(n+1)>0$ for some $\vartheta_*\in\Theta$ and some $n$. Fix $m\ge2$.
\begin{enumerate}
\item[(i)] For all $M,N\ge1$, $R^\Theta_N(M)/M\le e_m+C(M^{m-2}/N)^{1/2}$.
\item[(ii)] If $e_m>0$, then for every $0<\delta<e_m$ there are $C_\delta,M_\delta>0$ with $R^\Theta_N(M)/M\ge(e_m-\delta)\bigl(1-C_\delta(N/M^{m-1})^{1/2}\bigr)$ for $M\ge M_\delta$.
\end{enumerate}
Hence $R^\Theta_N(M)/M\to e_m$ (also for $e_m=0$, by (i)) if $M\to\infty$, $N/M^{m-2}\to\infty$ and $N/M^{m-1}\to0$. If $e_{m+1}<\varepsilon<e_m$, accuracy $\varepsilon$ per cluster costs $\Theta_\varepsilon(M^{m-1})$ counts.
\end{theorem}
Free modes are the case $\Theta=[0,1]$, $q=1$, $s=h$. There $e_{2k+1}=e_{2k}=E_{2k}(h)$, two steps merge, and the window of Theorem~\ref{th:stair} results. Without such a coincidence each further cumulant costs one factor $M$. For example, if the parameters of free modes are known to lie in $[0,\frac13]$, then $e_{m+1}<e_m$ for all $m$, because all derivatives $h^{(r)}$ with $r\ge2$ have fixed sign there. The levels need not tend to zero: if two labels share the count law but have different entropies, $e_m$ stays at least half the difference. Such a floor interpolates between the staircase and the wall.
\begin{proof}
\emph{(i)} If $N<m$, the constant estimator $\frac M2(\max s+\min s)$ suffices for large $C$. Let $N\ge m$, let $a$ be optimal and $\widehat S=Ma_0+\sum_{r\le m}a_rk_r$. The bias is at most $Me_m$. All cumulants of $X$ are $O(M)$, so $\EE|X-\EE X|^{2r}\le CM^r$. The proof of Lemma~\ref{le:kstat} gives $\Var k_r\le CM^r/N$. The standard deviation is at most $C(M^m/N)^{1/2}$.

\emph{(ii) Extremal measures.} By duality in $C(\Theta)$ there are probability measures $\nu_\pm$ on $\Theta$ with $\int\kappa_r\dd\nu_+=\int\kappa_r\dd\nu_-$ for $r\le m$ and $\int s\,\dd\nu_+-\int s\,\dd\nu_-=2e_m$. An extreme point of the set of maximizers has finite support, so $\nu_\pm$ may be taken finitely supported.

\emph{Exact matching with integer multiplicities.} Let $g=(g_1,\dots,g_d)$ be a basis of the span of $\kappa_1,\dots,\kappa_m$ modulo functions constant on $\Theta$. If $d=0$, no points $\zeta_i$ are needed below. There are interior points $\zeta_1,\dots,\zeta_d$ and directions $u_1,\dots,u_d$ for which the vectors $\partial_{u_i}g(\zeta_i)$ are linearly independent. Otherwise all derivatives of $g$ would lie in a proper subspace, some nontrivial combination of the $g_i$ would have zero gradient in the interior, and it would be constant on $\Theta$. Fix $\sigma>0$ with $(d+1)\sigma<1$, to be chosen small, and put $\ell=\lfloor\sigma M\rfloor$. Both arrays receive $\ell$ clusters with label $\vartheta_*$ and $\ell$ clusters at each $\zeta_i$. The other $M'=M-(d+1)\ell$ clusters are distributed according to $\nu_+$ in the first array and $\nu_-$ in the second, with multiplicities rounded to integers that sum to $M'$ in each array. The sums of $g$ then differ by $O(1)$, and sums of constants agree because both arrays have $M$ clusters. In the first array replace $\zeta_i$ by $\zeta_i+\tau_iu_i$. The equation $\ell\sum_i[g(\zeta_i+\tau_iu_i)-g(\zeta_i)]=O(1)$ with the prescribed right side has a solution $\tau=O(1/(\sigma M))$ for large $M$, by the inverse function theorem. Now all $\kappa_r$ with $r\le m$ have exactly equal sums. The entropies differ by at least $2e_mM'-o(M)\ge2(e_m-\delta)M$ if $\sigma$ is small and $M$ large.

\emph{Indistinguishability.} We show $\mathcal H^2\le C_\delta M^{1-m}$ for the two laws $P,Q$ of $X$, by the scheme of Lemma~\ref{le:close} with $V$ replaced by $M$. Constants and the meaning of ``large $M$'' may depend on $\sigma$, hence on $\delta$. Let $\varphi_\vartheta(z)=\sum_np_\vartheta(n)e^{zn}$. For $|z|\le r_0=\log(3/2)/q$, $|\varphi_\vartheta(z)-1|\le\frac12$, so $\log\varphi_\vartheta$ is analytic and bounded by 1 there, and $|\kappa_r(\vartheta)|\le r!\,r_0^{-r}$. Since the first $m$ cumulants of $X$ agree, $|L(z)|\le CM|z|^{m+1}$ for $|z|\le r_0/2$. After a real tilt $|\theta|\le r_0/4$ the $\ell$ clusters with label $\vartheta_*$ still have two adjacent values with probabilities bounded below. Thus $|F(\theta+it)|\le F(\theta)e^{-c\sigma Mt^2}$ for $|t|\le\pi$, and the same for $G$. All tilted variances lie between $c\sigma M$ and $CM$. For integers $n$ with $|n-a|\le M^{2/3}$ choose $\theta_n=O(|n-a|/M)$ such that $Q_{\theta_n}$ has mean $n$. In the inversion formula for $Q_{\theta_n}(n)$ the range $|t|\le M^{-2/5}$ contributes $(1+o(1))(2\pi V_{\theta_n})^{-1/2}$, because the logarithm of the centred characteristic function is $-V_{\theta_n}t^2/2+O(M|t|^3)$, uniformly by Cauchy's estimate for the third derivative of $\log\varphi_\vartheta$, and the rest is $O(e^{-cM^{1/5}})$. This replaces the use of the mode and gives $Q(n)\ge cM^{-1/2}G(\theta_n)e^{-\theta_nn}$. The bound \eqref{pointwise} follows with $M$ in place of $V$, with the split of the $t$-integral at $r_0/4$ instead of $\frac12$, and the summation is unchanged, with Hoeffding's inequality for the tails. The conclusion follows from \eqref{twopoint}.
\end{proof}

\paragraph{Hubbard dimers.} Let each cluster be two lattice sites, one in $A$ and one outside, with hopping $t>0$ and on-site interaction $U\ge0$, in the half-filled ground state (two electrons, total spin zero). The amplitude of the ionic configurations gives
\begin{equation}\label{dimer}
 p(0)=p(2)=\frac y2,\qquad p(1)=1-y,\qquad y=\frac12\Bigl(1-\frac U{\sqrt{U^2+16t^2}}\Bigr)\in(0,\tfrac12].
\end{equation}
The reduced state of the site is diagonal with weights $\frac y2,\frac{1-y}2,\frac{1-y}2,\frac y2$, so
\[
 s=\log2+h(y).
\]
The ratio $U/t$ may vary from dimer to dimer and is unknown.
\begin{corollary}[Staircase for Hubbard dimers]\label{co:hubbard}
Let $0\le U/t\le u$ with $u\in(0,\infty]$, let $I_u=[y(u),\frac12]$ be the corresponding interval of $y$, with $y(\infty)=0$, and let $\epsilon_k$ be the error of best uniform approximation of $h$ on $I_u$ by polynomials of degree at most $k$. For $M$ dimers and $k\ge1$ the minimax error per dimer from $N$ total electron counts tends to $\epsilon_k$ for $M^{2k-2}\ll N\ll M^{2k}$. The sequence $\epsilon_k$ is strictly decreasing, and accuracy $\varepsilon\in(\epsilon_{k+1},\epsilon_k)$ costs $\Theta_\varepsilon(M^{2k})$ counts.
\end{corollary}
\begin{proof}
The centred cumulant generating function of one dimer is $\log(1+y(\cosh z-1))$. It is even in $z$. In its expansion $\sum_{r\ge1}\frac{(-1)^{r-1}}ry^r(\cosh z-1)^r$ the power $y^r$ first appears at order $z^{2r}$, with nonzero coefficient. So the odd cumulants beyond the constant mean vanish, and $\kappa_{2r}$ is a polynomial in $y$ of exact degree $r$ without constant term. Therefore $\kappa_1,\dots,\kappa_{2k}$ and the constants span the polynomials of degree at most $k$, also after adding $\kappa_{2k+1}$. Hence $e_{2k}=e_{2k+1}=\epsilon_k$, and Theorem~\ref{th:cluster} applies with $\Theta=I_u$ and $\vartheta_*$ any $y\in(0,\frac12]$. For $u=\infty$ the endpoint $y=0$ is a limit of dimers with finite $U/t$; since $s$ and $p$ are continuous, including it does not change the minimax risk. Part (i) with $m=2k$ covers $N\gg M^{2k-2}$ and part (ii) with $m=2k+1$ covers $N\ll M^{2k}$, so the window has no hole near $N\asymp M^{2k-1}$. For $r\ge2$ the derivative $h^{(r)}$ has a fixed sign in the interior of $I_u$. So, by Rolle's theorem, $h$ minus a polynomial of degree at most $k$ has at most $k+1$ zeros. Its error alternates at no more than $k+2$ points, while $\epsilon_{k+1}=\epsilon_k$ would require $k+3$.
\end{proof}
Table~\ref{tab:hubbard} lists the first steps. For $u=\infty$ they decay like $k^{-2}$. For bounded $U/t$ the interval avoids the singularity of $h$ and they decay geometrically. The gap of the dimer closes as $U/t\to\infty$, so $u=\infty$ is a limit of the gapped situation. If instead the electron number $X_j$ on the $A$-site of every dimer is recorded separately, the mean of $\mathbf 1\{X_j\ne1\}$ over the snapshots estimates $y_j$, and $O_\varepsilon(1)$ snapshots suffice, as in Proposition~\ref{pr:modes}(i).
\begin{table}[htbp]
\centering\small
\caption{Step heights $\epsilon_k$ in nats per dimer for unknown $U/t\in[0,u]$, from linear programming on a grid (rounded, not certified).}\label{tab:hubbard}
\begin{tabular}{rrrrrr}
\toprule
$u$ & smallest $y$ & $\epsilon_1$ & $\epsilon_2$ & $\epsilon_3$ & $\epsilon_4$\\\midrule
$\infty$ & 0 & 0.112 & 0.0255 & 0.0122 & 0.0069\\
16 & 0.0149 & 0.0945 & 0.0163 & 0.0061 & 0.0026\\
8 & 0.0528 & 0.0706 & 0.0082 & 0.0024 & 0.0007\\
4 & 0.1464 & 0.0373 & 0.0021 & 0.0004 & 0.00007\\\bottomrule
\end{tabular}
\end{table}

\paragraph{Limits of this section.} The interactions act inside clusters. For two states with exactly equal first $m$ cumulants, the indistinguishability argument uses two properties of the total count: a cumulant generating function that is analytic and of size $O(V)$ in a fixed complex neighbourhood of zero, which also controls the tails, and Gaussian decay of the characteristic function under small tilts for all $|t|\le\pi$. These are plausible for gapped systems with weak coupling between clusters, but we do not prove them. Constructing matched pairs with a macroscopic entropy difference is a separate problem, since the entropy is then no longer a sum over clusters. A staircase for genuinely extended interacting systems remains open.

\section{A Chern insulator and trivial SSH chains}\label{sec:pair}
The extremal spectra of Theorem~\ref{th:sharp} are engineered. We now show that the obstruction occurs for two standard translation-invariant models with nearest-neighbour hopping and two orbitals per cell. Their Bloch matrices are
\begin{align*}
 \HC(k)&=\sin k_x\,\sigma_x+\sin k_y\,\sigma_y+(-1+\cos k_x+\cos k_y)\,\sigma_z,\\
 \HS(k)&=(1+t\cos k_x)\,\sigma_x+t\sin k_x\,\sigma_y+\tfrac1{20}\cos k_y\,I_2,\qquad0<t<1 .
\end{align*}
$\HC$ is the Qi--Wu--Zhang model \cite{QWZ} at mass $-1$, whose filled band has Chern number of modulus one. $\HS$ is a stack of SSH chains \cite{SSH} in the trivial phase with ordinary hopping between chains. With $a=\cos k_x$ and $b=\cos k_y$ the squared length of the vector in $\HC$ is $1+2(1-a)(1-b)\ge1$. The energies of $\HS$ have distance at least $1-t-\frac1{20}$ from zero, which is at least $0.138$ for $t\le0.812$. So at zero chemical potential exactly the lower band is filled on every torus. The subsystem $A$ is a band of $L_x/2$ adjacent columns of an $L_x\times L_y$ torus, bounded by two straight cuts of length $L_y$ between cells.

\begin{theorem}\label{th:pair}
For every even $L_x\ge12$ and every $L_y\ge12$ there is $t\in(0.787,0.812)$ such that the ground states of $\HC$ and $\HS$ have exactly equal $\kappa_1$ and $\kappa_2$ and $\kappa_3=0$ in $A$, while
\[
 S^{\mathrm S}-S^{\mathrm C}\ge0.12\,L_y,\quad S^{\mathrm C}\le0.86\,S^{\mathrm S},\quad\kappa_4^{\mathrm S}-\kappa_4^{\mathrm C}\ge0.1\,L_y,\quad0.2\,L_y\le\kappa_2\le0.23\,L_y .
\]
\end{theorem}
\begin{corollary}\label{co:pair}
Suppose both states, including the value of $t$, are known. Deciding which one was prepared with error probability at most $\frac13$ from independent total counts in $A$ requires, and is possible with, $\Theta(L_y^2)$ counts, with constants independent of $L_x$. With $N=o(L_y^2)$ counts every entropy estimator has mean absolute error at least $(0.06-o(1))L_y$ on one of the two states.
\end{corollary}
\begin{proof}
Lemma~\ref{le:close} with $m=3$ gives $\mathcal H^2\le CL_y^{-2}$ per count, hence the necessity and, by \eqref{twopoint}, the last claim. For sufficiency use $k_4$. Its variance is at most $CL_y^4/N$ by Lemma~\ref{le:kstat}, and its means differ by at least $L_y/10$.
\end{proof}
The proof of Theorem~\ref{th:pair} is computer-assisted and is given in Appendix~\ref{app:pair}. The equality of the odd cumulants follows from symmetries of the models, that of $\kappa_2$ from tuning $t$. The true relative entropy difference is about $17\,\%$ at all sizes examined numerically. The two Hamiltonians are not isospectral, unlike the pairs in Appendix~\ref{app:conn}.

\section{How much resolution removes the staircase}\label{sec:res}
Put $\bar h(x)=h(x)$ for $x\le\frac12$ and $\bar h(x)=\log2$ for $x\ge\frac12$, a concave nondecreasing function with $|h(a)-h(b)|\le\bar h(|a-b|)$ on $[0,1]$.
\begin{proposition}[Mode-resolved counting]\label{pr:modes}
\emph{(i)} If an eigenbasis of the restricted correlation matrix $C$ is known and the occupation of each eigenmode is recorded on $N$ copies, some estimator has error at most $M\,\bar h(1/(2\sqrt N))$ for all spectra.
\emph{(ii)} For arbitrary unknown $C$ there is a nonadaptive protocol, consisting of number-conserving rotations of disjoint pairs of modes followed by a readout of all occupations, with error at most $M\,\bar h(\sqrt3\,M/\sqrt N)$.
\end{proposition}
\begin{proof}
(i) The mean $\hat\lambda_i$ of $N$ readings satisfies $\EE|\hat\lambda_i-\lambda_i|\le1/(2\sqrt N)$. Use $\sum h(\hat\lambda_i)$ and Jensen's inequality. (ii) The pairs of modes split into $M-1$ perfect matchings for even $M$, and into $M$ matchings omitting one mode each for odd $M$. For each matching read, on all its pairs $(a,b)$, the occupations of $(a_a\pm a_b)/\sqrt2$ in one setting and of $(a_a\pm ia_b)/\sqrt2$ in another. Their differences have means $2\,\mathrm{Re}\,C_{ab}$ and $-2\,\mathrm{Im}\,C_{ab}$ for $C_{ab}=\langle a_a^\dagger a_b\rangle$. One more setting reads all $a_a$. With $n$ copies in each of at most $2M+1$ settings, all entries are estimated without bias and with variance at most $1/(4n)$ for each real and imaginary part, so $\EE\|\widehat C-C\|_F^2\le M^2/(2n)$. Projecting the eigenvalues to $[0,1]$ does not increase the Frobenius distance to $C$. The ordered eigenvalues differ in total by at most $\sqrt M\|\widehat C-C\|_F$, and two applications of Jensen's inequality give the error $M\bar h(\sqrt{M/(2n)})$. For $N\ge2M+1$ take $n\ge N/(6M)$; for smaller $N$ the bound is trivial.
\end{proof}
Thus $O_\varepsilon(1)$ copies suffice in case (i) and $O_\varepsilon(M^2)$ in case (ii), with powers that do not depend on $\varepsilon$, against $\Theta_\varepsilon(M^{2k})$ for the total count. Part (ii) is a simple form of correlation-matrix tomography, included for comparison; neither its novelty nor its optimality is claimed. In the Hamiltonians of Appendix~\ref{app:conn} the matrix $C$ is diagonal in the lattice sites, so site-resolved snapshots without any rotation give the entropy to accuracy $\varepsilon n^2$ from $O_\varepsilon(1)$ copies, and the same snapshots reduced to their totals require $\Theta_\varepsilon(n^{4k})$.

Between these extremes there is an exact law. Let $B$ divide $M$, and consider subsystems of $M/B$ mutually uncorrelated blocks of $B$ modes. On each copy the particle number of every block is recorded. Let $R_N(M,B)$ be the minimax risk.
\begin{theorem}[Resolution law]\label{th:resolution}
Fix $k\ge1$. There are $C_k,B_k$ with
\begin{align*}
 \frac{R_N(M,B)}M&\le E_{2k}(h)+C_k\Bigl(\frac{B^{2k-1}}{MN}\Bigr)^{1/2}&&(N\ge2k),\\
 \frac{R_N(M,B)}M&\ge\Bigl(E_{2k}(h)-\frac{C_k}{B^2}\Bigr)\Bigl(1-C_k\Bigl(\frac{MN}{B^{2k+1}}\Bigr)^{1/2}\Bigr)&&(B\ge B_k,\ N\ge1).
\end{align*}
\end{theorem}
\begin{proof}
For the upper bound apply the estimator of Theorem~\ref{th:stair} to each block and add. The biases sum to at most $ME_{2k}(h)$ and, by independence, the variances to at most $(M/B)C_kB^{2k}/N$. For the lower bound take the pair $\lambda,\mu\in[0,1]^B$ used for \eqref{stairlow} and compare the states whose blocks all have spectrum $\lambda$, or all $\mu$. The entropies differ by $M/B$ times the difference for one block, and the data are $NM/B$ independent draws from one of the two block laws.
\end{proof}
\begin{corollary}[Critical resolution]\label{co:resolution}
Let $B=M^{\beta+o(1)}$ with $0<\beta\le1$ and $E_{2k+2}(h)<\varepsilon<E_{2k}(h)$. The number of copies needed for accuracy $\varepsilon$ per mode is $M^{\beta(2k+1)-1+o(1)}$ if $\beta>1/(2k+1)$, and is bounded if $\beta<1/(2k+1)$. A bounded number suffices for every fixed $\varepsilon$ if $B=M^{o(1)}$, and for no fixed $\beta>0$ does it suffice for every $\varepsilon$.
\end{corollary}
\begin{proof}
The lower bound forces $MN\ge c_\varepsilon B^{2k+1}$. The upper bound with $k+1$ shows that $N\ge\max(2k+2,C_\varepsilon B^{2k+1}/M)$ suffices. For $B=M^{o(1)}$ the second quantity tends to zero for every $k$. For fixed $\beta>0$ choose $k$ with $\beta(2k+1)>1$.
\end{proof}

For the pair of Section~\ref{sec:pair} a single snapshot can be enough.
\begin{proposition}\label{pr:snapshot}
Let $L_x,L_y\ge12$ with $L_x$ even, and record on one copy the difference $D$ between the particle numbers of the two orbitals, summed over $A$. For $0<t<\frac{19}{20}$ this decides between $\HC$ and $\HS$ with error probability at most $40/(L_xL_y)$.
\end{proposition}
\begin{proof}
The matrix $\sigma_z$ anticommutes with the traceless part of $\HS$, so the diagonal of its band projector is $\frac12$ and $\langle D\rangle=0$. For $\HC$, $\langle D\rangle=\frac12L_xL_y\mu_L$, where $\mu_L$ is the average of $-d_z/|d|$ over the momentum grid. A ball-arithmetic enclosure of the average over the whole torus gives a value above $0.47$. By \eqref{strip} below with $a=\frac12$, the function $d_z/\sqrt{d\cdot d}$ is analytic and bounded by 2 for imaginary parts up to $\frac12$ in either momentum, so each axis contributes at most $4/(e^6-1)<0.01$ to the difference between grid average and integral. Hence $\mu_L>0.45$. In both states $\Var D\le\tr C=\frac12L_xL_y$. Decide at half the mean difference and use Chebyshev's inequality.
\end{proof}

\section{Laboratory scale}\label{sec:lab}
Table~\ref{tab:shots} gives floating-point estimates of the number of total counts that separate the two states of Theorem~\ref{th:pair} with $5\,\%$ error on either side, if each atom is detected independently with known efficiency $\eta$. They assume zero temperature, no false counts and exact matching of $\kappa_2$. The test is the likelihood-ratio test between the two known laws of the count. Since the laws are nearly equal, its error is approximated by $\Phi(-\sqrt{N}\,\mathcal H)$ with the standard normal distribution function $\Phi$, which gives $N=(1.645)^2/\mathcal H^2$; $\mathcal H$ is computed from the exact spectra.
\begin{table}[htbp]
\centering\small
\caption{Total counts $N=(1.645)^2/\mathcal H^2$ at which the likelihood-ratio test between the Chern and SSH states has about 5\,\% error on either side.}\label{tab:shots}
\begin{tabular}{rrrrr}
\toprule
$L_x\times L_y$ & $\eta=1$ & $\eta=0.99$ & $\eta=0.95$ & $\eta=0.9$\\\midrule
$12\times12$ & $6.1\cdot10^3$ & $1.5\cdot10^4$ & $1.1\cdot10^5$ & $6.7\cdot10^5$\\
$12\times25$ & $2.5\cdot10^4$ & $6.3\cdot10^4$ & $6.0\cdot10^5$ & $4.1\cdot10^6$\\
$12\times50$ & $9.6\cdot10^4$ & $2.5\cdot10^5$ & $2.7\cdot10^6$ & $2.0\cdot10^7$\\
$24\times24$ & $2.3\cdot10^4$ & $1.1\cdot10^5$ & $3.1\cdot10^6$ & $3.7\cdot10^7$\\\bottomrule
\end{tabular}
\end{table}
Loss is costly because every filled mode in the interior adds variance $\eta(1-\eta)$. This noise grows with the area of $A$, the signal only with the length of the cut. For comparison, continuum microscopes of fermionic gases report detection fidelities above $99.5\,\%$ and full counting statistics \cite{Dixmerias}, a Fermi--Hubbard microscope data set of $36\,485$ snapshots has been analysed \cite{Bojovic}, and the Qi--Wu--Zhang model has been realized with ultracold fermions \cite{Liang}, though not, to our knowledge, with site-resolved counting of an insulating ground state. Temperature, disorder and drifts are not included. At nonzero temperature the state of the whole system is mixed and $S$ is no longer an entanglement entropy.

\section{Verification, scope and limitations}
\paragraph{Computations.} Theorem~\ref{th:pair} and the constant in Proposition~\ref{pr:snapshot} rely on enclosures in ball arithmetic with python-flint. The remaining numerical statements are floating-point diagnostics. The exact scaling of Lemma~\ref{le:close} was checked for pairs with matched moments up to order five, and the Hubbard dimer formulas by exact diagonalization. The computations of version~1.0 are described in Appendices~\ref{app:est} and~\ref{app:conn} and in its supplement.
\paragraph{Scope.} The lower bounds concern experiments that record the total number only. They are worst-case bounds over spectra or cluster labels, for fixed step $k$ and growing $M$. Constants are not computed and no uniformity in $k$ is claimed. The transition region $N\asymp M^{2k}$ is not resolved. Theorem~\ref{th:resolution} assumes uncorrelated blocks, Theorem~\ref{th:cluster} uncorrelated clusters. Theorem~\ref{th:pair} concerns a specified pair of lattice models. No statement about gravitational entropy or Heisenberg uncertainty is made.
\paragraph{Novelty.} The duality of moment matching and approximation, Newton's identities, k-statistics, tilting, the Ibragimov constant and, up to logarithms, the closeness of Poisson binomial laws with matched moments are known. That $E_m(h)$ is the largest error left by $m$ known moments of a distribution on $[0,1]$ is an instance of the duality and was stated for the binary entropy in \cite{Hernandez}, shortly before version~1.0 and in a different setting. For the exact-data part we therefore propose as new only what concerns finite spectra and their physical realization. The proposed contributions are the staircase with matching bounds and its levels, its extension to interacting clusters with the explicit Hubbard case, the certified pair of standard models, the resolution law, and from version~1.0 the results for finite spectra, the thresholds for exact recovery and the Hamiltonian realizations. Within version~1.0, Appendix~A of \cite{K31} already contained the dimer witness, the upper bound $D_m(M)\le2ME_m(h)$ and translation-invariant realizations with range growing in $m$. Priority statements rest on limited searches and are provisional.
\paragraph{Data and code.} The scripts and certificate outputs for the new results accompany this version in the archive\\ \texttt{HAC\_ENTANGLEMENT\_FCS\_supplement\_2\_0.zip}.\\ Those of version~1.0 remain available with version~1.0 as\\ \texttt{HAC\_ENTANGLEMENT\_FCS\_supplement\_1\_0.zip}.

\section*{Use of generative AI and verification status}
This preprint has not been peer reviewed. It was produced in collaboration with large language models: Gemini (Google), Claude (Anthropic) and ChatGPT (OpenAI). The author contributed the ideas, planned and organized the research and formulated the tasks. The models were used extensively, including for exploratory mathematical reasoning, formulation of lemmas, derivation and checking of proof arguments, computations, literature searches, and preparation of the manuscript. Verification has been carried out by AI-assisted audits and computer certificates only; no human specialist review has yet taken place. The staircase, the two-model pair and the resolution law passed separate-context AI audits. So did the section on interacting clusters after corrections of its wording and quantifiers; these last corrections, and later clarifications of several proofs and of the relation to earlier work, were checked by the authoring model only. AI-assisted checks do not constitute independent mathematical peer review. The author takes full responsibility for the content of this manuscript. Corrections are welcome: \texttt{giedrius@mazeikapartners.lt}.

\appendix
\section{Proof of Theorem~\ref{th:pair}}\label{app:pair}
Write $L=L_x$, $n=L/2$. Transverse momentum is conserved, so the correlation matrix of $A$ is the direct sum over $k_y\in\frac{2\pi}{L_y}\mathbb Z_{L_y}$ of $L\times L$ matrices $C$ with blocks $p_{x-x'}$, where $p_r=\frac1L\sum_{k_x}e^{ik_xr}P(k_x,k_y)$ and $P$ projects on the filled band. Let $K$ be the corresponding matrix between $A$ and its complement, and $W=C(1-C)=KK^\dagger$, so that $0\le W\le\frac14$. Let $\widetilde H(w)$ be the value of $h$ at $\lambda(1-\lambda)=w$. It is increasing and concave with $\widetilde H(0)=0$, since $\widetilde H'(w)=2\,\mathrm{artanh}(\varsigma)/\varsigma$ with $\varsigma=\sqrt{1-4w}$. Per transverse momentum,
\[
 s=\tr\widetilde H(W),\qquad v=\tr W=\|K\|_F^2,\qquad q=\tr(W-6W^2)
\]
are the contributions to $S$, $\kappa_2$, $\kappa_4$. For $\HS$ they do not depend on $k_y$.

\paragraph{Odd cumulants.} $\sigma_x\HC(-k)^*\sigma_x=-\HC(k)$, so the spectrum of $C$ at $-k_y$ is the reflection $\lambda\mapsto1-\lambda$ of that at $k_y$. For $\HS$, $\sigma_zC\sigma_z=1-C$. Both total spectra are symmetric under the reflection. Hence $\kappa_3=0$ and both means equal half the number of modes.

\paragraph{Polynomial bounds.} The certificate proves $Q(w)\le\widetilde H(w)\le u(4w)$ on $[0,\frac14]$ for $Q(w)=4.9702\,w-16.803\,w^2$ and
\[
 u(y)=0.0017+1.66356y-5.61066y^2+17.29472y^3-28.42154y^4+22.92071y^5-7.15513y^6 .
\]
Since $Q(w)=c_2w+c_4(w-6w^2)$ with $c_4=16.803/6$ and $c_2=4.9702-c_4>0$, one has $S^{\mathrm S}\ge c_2\kappa_2+c_4\kappa_4^{\mathrm S}$. For $\HC$ split $A$ into the two columns next to one cut, the two next to the other, and single deeper columns. The trace of a concave function does not decrease when a matrix is replaced by its diagonal blocks, so
\[
 s\le\tr u(4W_{(1)})+\tr u(4W_{(2)})+\sum_{i\text{ deep}}2\widetilde H(\tfrac12\tr W_{ii}),\qquad q\le v-6\|W_{(1)}\|_F^2-6\|W_{(2)}\|_F^2,
\]
with $4\times4$ matrices $W_{(j)}$. By Jensen's inequality $\tr W_{ii}$ may first be averaged over $k_y$.

\paragraph{Strips.} For complex momenta the projector of $\HC$ is $\frac12(1-d\cdot\sigma/\sqrt{d\cdot d})$ with $d\cdot d=1+2(1-\cos k_x)(1-\cos k_y)$. If one momentum is real and the other has imaginary part of modulus at most $a$, then $\mathrm{Re}(d\cdot d)\ge R_0=1-4(\cosh a-1)$ and the imaginary part of $d$ has length at most $s_0=\sinh a$. Hence, if $R_0>0$,
\begin{equation}\label{strip}
 \|P\|\le\Pi_a=\frac12\Bigl(1+\frac{\sqrt{R_0+s_0^2}+s_0}{\sqrt{R_0}}\Bigr).
\end{equation}
For complex $k_y$ the matrix $W$ means the analytic continuation $\chi_AP\,(1-\chi_A)\,P\chi_A$, with $\chi_A$ the projection to the columns of $A$. It is no longer Hermitian, but $\|W\|\le\|P\|^2\le\Pi_a^2$. Likewise $\|W_{(j)}\|_F^2$ is continued as $\tr W_{(j)}^2$, which agrees with it for real $k_y$. The average over an $m$-point grid of a $2\pi$-periodic function analytic and bounded by $B_0$ in the strip differs from its integral by at most $2B_0/(e^{am}-1)$. Applied with $a=\frac12$ to $\tr W$, $\tr W_{ii}$, $\tr u(4W_{(j)})$ and $\tr W_{(j)}^2$, this compares every $L_y\ge64$ with a 128-point grid. For $12\le L_y\le63$ the actual grids are computed. Shifting $k_x$ by $\pm0.6i$ gives, on the infinite line, $\|\hat p_r\|_F\le Dq_0^{|r|}$ with $q_0=e^{-0.6}$ and $D=\Pi_{0.6}$, since $P$ has rank one. For $\HS$ the off-diagonal entry of $P$ is $-\frac12(1+tz)^{1/2}(1+t/z)^{-1/2}$ up to conjugation, and the binomial series gives, for $r>b$,
\[
 \|\hat p_{\pm r}\|_F\le D_bt^r,\qquad D_b=\frac1{2\sqrt{\pi b}}\Bigl(4+\frac1{(1-t^2)(2b-1)^2}\Bigr)^{1/2}.
\]

\begin{lemma}[Comparison of widths]\label{le:width}
Let $\|\hat p_r\|_F\le Dq^{|r|}$ for $|r|>b$ and let $L\ge L_1=4b$ be even. Up to relabelling columns by their distance from the nearer cut and embedding in a common space,
\[
 \|W_L-W_{L_1}\|_1\le2\rho\,(2\|K_{L_1}\|_F+4\rho),\quad
 \rho^2=\frac{8D^2}{(1-q^{L_1})^2}\sum_{s>b}s\,q^{2s}+2b^2\Bigl(\frac{2Dq^{2b}}{1-q^{L_1}}\Bigr)^2 .
\]
\end{lemma}
\begin{proof}
Let $K_0$ keep only the entries for which both columns lie within $b$ of the same cut, with $p_r$ replaced by $\hat p_r$. It is the same for all $L\ge4b$. The ring blocks are $p_r=\sum_m\hat p_{r+mL}$. Entries outside the two corners have ring distance $\min(r,L-r)>b$, there are at most $\min(r,L-r)$ of them for each $r$, and $\|p_r\|_F\le2Dq^{\min(r,L-r)}/(1-q^L)$. Inside the corners $r\le2b-1$ and the alias terms sum to at most $2Dq^{2b}/(1-q^L)$. So $\|K_L-K_0\|_F\le\rho$, and $\|KK^\dagger-K_0K_0^\dagger\|_1\le(\|K\|_F+\|K_0\|_F)\|K-K_0\|_F$.
\end{proof}
For continuously differentiable $f$, $|\tr f(X)-\tr f(Y)|\le\sup|f'|\,\|X-Y\|_1$. The constants are 1 for $v$, 2 for $w-6w^2$, 4 for the Chern bound on $q$, and at most $4\sum_ii|u_i|$ for $w\mapsto u(4w)$, where $u_i$ are the coefficients of $u$. For $\HC$ the lemma is averaged over $k_y$; its right side is concave in $\|K_{L_1}\|_F^2=v$ and $\rho$ does not depend on $k_y$. A column at distances $i,i'>b$ from the cuts satisfies
\[
 \tr W_{ii}\le\frac{D^2}{(1-q^L)^2}\Bigl(\frac{q^{2i}+q^{2i'}}{1-q^2}+Lq^L\Bigr)\le\frac{4D^2}{(1-q^L)^2}\,\frac{q^{2i}+q^{2i'}}{1-q^2}\qquad(L\ge120),
\]
and by $\widetilde H(w)\le3\sqrt w$ these columns contribute a geometric series independent of $L$. The certificate uses $L_1=120$ for $\HC$ and $L_1=160$ for $\HS$ and computes smaller widths directly.

\paragraph{Matching.} For each even $L\le160$ an interval $(t_1,t_2)$ of width $0.003$ is fixed; that of $L=160$ is used beyond. All intervals lie in $(0.787,0.812)$. For $\HS$, $C=\frac12(1+U_{\mathrm{off}})$ with an off-diagonal real block $U$, and $W=\frac14(1-UU^{\mathsf T})\oplus\frac14(1-U^{\mathsf T}U)$. The certificate verifies $v^{\mathrm S}(t_1)<\kappa_2^{\mathrm C}/L_y<v^{\mathrm S}(t_2)$ for every $L$ and $L_y$, so some $t$ in the interval matches $\kappa_2$ exactly. The minimum of $q^{\mathrm S}$ over the interval is bounded from 30 midpoints and
\[
 |\partial_tq^{\mathrm S}|\le4\|K\|_F\|\partial_tK\|_F,\qquad\|\partial_tK\|_F^2\le\frac\pi2\sup\|\partial_tP\|_F\,\sup\|\partial_{k_x}\partial_tP\|_F .
\]
The last inequality follows from $\min(r,L-r)\le\frac L4|1-e^{2\pi ir/L}|$ and Parseval's identity. With $\varphi=\arg(1+te^{ik})$ one has $\|\partial_tP\|_F=|\partial_t\varphi|/\sqrt2$, $\|\partial_k\partial_tP\|_F=((\partial_k\partial_t\varphi)^2+(\partial_t\varphi\,\partial_k\varphi)^2)^{1/2}/\sqrt2$, $|\partial_t\varphi|\le(1-t^2)^{-1}$, $|\partial_k\partial_t\varphi|\le(1-t)^{-2}$ and $|\partial_k\varphi|\le t/(1-t)$.

Combining these steps, the certificate verifies the inequalities of Theorem~\ref{th:pair} for all even $12\le L_x\le160$ and for $L_x>160$, each for $L_y=12,\dots,63$ and for all $L_y\ge64$. The smallest certified values are $0.1231$ for the entropy gap per unit length, $0.1407$ for the relative gap and $0.1251$ for the $\kappa_4$ gap. An independent floating-point diagonalization of the real-space Hamiltonians on seven tori from $12\times12$ to $36\times12$ gives relative gaps between $17.1\,\%$ and $17.4\,\%$. \qed

\section{Optimal estimation from exact cumulants}\label{app:est}
This appendix reproduces the corresponding section of version~1.0. It compares deterministic errors at an equal cumulant budget.
\subsection{The finite-cutoff Song estimator}
The convergent cutoff expansion in \cite{Song11} can be expressed per eigenvalue as
\begin{equation}\label{song}
 s_m(x)=\sum_{j=1}^m\frac{x(1-x)^j+(1-x)x^j}{j}.
\end{equation}
For even $m$ its degree-$m+1$ term cancels, leaving degree at most $m$. This is the largest standard cutoff available at that even cumulant budget. Its coefficient of $\kappa_r$ for even $2\le r\le m$ is $2\sum_{j=r-1}^m |s(j,r-1)|/(j!j)$, with $s(j,k)$ the signed Stirling numbers of the first kind; odd coefficients vanish. We compare this convergent cutoff, not the formal infinite series obtained by replacing the coefficients by their limiting values. The entropy series follows by expanding the two logarithms. Hence $0\le s_m\le h$ and $r_m=h-s_m$ is symmetric and vanishes at 0 and 1. Put $R_m=\|h-s_m\|_\infty$.

\begin{theorem}[Song cutoff asymptotic]\label{th:song}
Along even $m$, $m R_m\to C_S$, where
\begin{equation}\label{songlim}
 C_S=\max_{a>0}a\mathsf E_1(a)=a_*e^{-a_*},\quad
 \mathsf E_1(a)=\int_a^\infty\frac{e^{-t}}{t}\dd t,
\end{equation}
and $a_*$ is the unique solution of $\mathsf E_1(a_*)=e^{-a_*}$. Numerically $a_*\approx0.4348182$ and $C_S\approx0.2814936$.
\end{theorem}
\begin{proof}
By symmetry take $0\le x\le1/2$. The tail $(1-x)\sum_{j>m}x^j/j$ is at most $x^{m+1}/(m+1)$ and is uniformly negligible on multiplication by $m$. Write $a=mx$ in the other tail $x\sum_{j>m}(1-x)^j/j$. Its scaled value is bounded by $(1-x)^{m+1}m/(m+1)\le e^{-a}$. For $a<1/2$, splitting the sum at $\lfloor1/x\rfloor$ gives a bound $a(\log(1/a)+C)$: the first part uses the harmonic sum and the remainder is bounded using $1/j\le Cx$ and a geometric series. Both bounds tend to zero at the respective ends $a\to\infty$ and $a\to0$. On compact positive $a$ intervals, the Riemann sums converge uniformly to $a\int_1^\infty e^{-at}\dd t/t$; uniformity follows from $m\log(1-a/m)\to-a$ and an exponential tail bound with the smallest $a$ in the interval. These estimates localize the maximum and prove the limit. The derivative of $a\mathsf E_1(a)$ is $\mathsf E_1(a)-e^{-a}$. Since $e^a\mathsf E_1(a)=\int_0^\infty e^{-u}\dd u/(u+a)$ strictly decreases from infinity to zero, the maximizer is unique and the stated identity follows.
\end{proof}

\subsection{Optimal polynomials and the endpoint property}
\begin{theorem}[Optimal polynomial estimators]\label{th:lower}
For known $M$, among polynomial-sum estimators from the first $m$ cumulants, the smallest worst absolute error is $ME_m(h)$, attained by $p_m^*$. Among polynomial lower bounds $q\le h$ of degree at most $m$, the smallest worst error is $2ME_m(h)$, attained by $q_m^*=p_m^*-E_m(h)$. Moreover,
\begin{equation}\label{ends}
 q_m^*(0)=q_m^*(1)=0,
\end{equation}
so its sum can be computed without knowing $M$ and has no contribution from exactly empty or full modes.
\end{theorem}
\begin{proof}
The worst error of a polynomial-sum estimate is $M\|h-p\|_\infty$ since all eigenvalues may be placed at a maximizer of the absolute error. If $q\le h$ and $d=\max(h-q)$, then $\|h-(q+d/2)\|_\infty\le d/2$, implying $d\ge2E_m(h)$; equality is attained by $q_m^*$. The unique best uniform polynomial is symmetric. Using $y=4x(1-x)$ as above, it has the form $Q_k(y)$, $k=\lfloor m/2\rfloor$. For $0<y<1$,
\[
 H'(y)=\frac12\int_0^1\frac{\dd t}{1-t^2+yt^2}.
\]
Differentiation shows $H^{(k+1)}$ has strict sign $(-1)^k$. For $k\ge1$ Rolle's theorem implies $H-Q_k$ has at most $k$ interior stationary points. Its $k+2$ alternation nodes must therefore include both endpoints. The divided difference of order $k+1$ at these nodes has sign $(-1)^k$, by the generalized mean value theorem (continuity on the closed interval, differentiability in its interior). If the residual at zero is $\sigma E_m$, the alternating barycentric signs give the divided difference sign $(-1)^{k+1}\sigma$. Hence $\sigma=-1$, so $Q_k(0)=E_m(h)$ because $H(0)=0$. For $k=0$ the best constant is $\log2/2$ and the same conclusion is immediate. Since both $x=0$ and $x=1$ map to $y=0$, \eqref{ends} holds. Reflection gives $P_r(1-x)=(-1)^r P_r(x)$ for $r\ge2$, and the endpoints remove the constant and $P_1$ terms. The lower estimator uses only even cumulants.
\end{proof}
The polynomial estimator is asymptotically minimax among \emph{all} exact-data estimators at fixed $m$ as $M$ increases: its excess risk above \eqref{risk} is at most $C_m/(2M)$. It need not be exactly minimax for each finite $M$. For a fair comparison, centering the Song estimator by $R_m/2$ gives error $MR_m/2$. Comparing lower with lower (or centered with centered) gives
\begin{equation}\label{comparison}
 \frac{R_m}{2E_m(h)}\sim\frac{C_S}{\nu_1(2)}m,
\end{equation}
whereas raw Song versus two-sided minimax gives twice that ratio. These are uniform worst-case comparisons, not global pointwise dominance claims.

For $m=2$, strict concavity of $H$ follows from the integral above. Its best affine approximant is the endpoint chord shifted upward by half the maximum chord residual. Thus
\begin{align*}
 A_2=A_3&=h(x_*)-4x_*(1-x_*)\log2,\\
 \frac{\log((1-x_*)/x_*)}{4(1-2x_*)}&=\log2,\quad 0<x_*<1/2.
\end{align*}
The lower bound $q_2^*(x)=4\log2\,x(1-x)$ recovers the known variance bound \cite{Zhang}; the Song cutoff is $(5/2)x(1-x)$. An explicit (not generally optimal) endpoint-vanishing lower polynomial of order $m=2k$ follows from \eqref{cheb}:
\[
 \sum_{j=1}^k\frac{1-T_{2j}(2x-1)}{j(4j^2-1)}\le h(x),
\]
with uniform error $O(m^{-2})$.

\subsection{Certified numerical lower estimators}\label{sec:cert}
In floating-point approximations of $p_m^*$, simply subtracting a certified absolute-error constant can introduce a nonzero endpoint value. To avoid a volume-size error from this offset we construct an exactly endpoint-vanishing rational lower polynomial. Let $p$ be a symmetric rational proposal and $u=p-p(0)$. Choose rational $L\ge1$ with $u\le Lh$ and put $\widetilde q=u/L$. It then satisfies \eqref{ends} exactly and is a certified lower polynomial, without asserting that it is the exact optimal polynomial.

The certificate uses a grid $x_j=j^2/(2N^2)$, $0\le j\le N=2048$, on $[0,1/2]$. At rational grid points use rational bounds on the logarithm obtained from $\log v=2\sum_{k\ge0}z^{2k+1}/(2k+1)$, $z=(v-1)/(v+1)$, after reducing $v$ by powers of two to $[1,2]$. The tail after $K$ terms is bounded in absolute value by $2|z|^{2K+1}/((2K+1)(1-z^2))$. For each cell $[a,b]$ let $B\ge\|u''\|_\infty$. Concavity gives $h\ge \ell_h$, its endpoint chord; $u\le\ell_u+B(x-a)(b-x)/2$. For $a>0$, sufficient conditions for $u\le Lh$ are
\[
 u(v)+B(b-a)^2/8\le Lh(v),\qquad v=a,b.
\]
At $a=0$, use $h(x)\ge xh(b)/b$ and the fact that both functions vanish at zero. It suffices that $u(b)+Bb^2/2\le Lh(b)$. Rational lower enclosures for $h(v)>0$ and upward rounding of $L$ certify these conditions. Reflection covers the other half of the interval. For a Chebyshev expansion $u=\sum_j c_j T_j(2x-1)$ one may take $B=\sum_j |c_j|4j^2(j^2-1)/3$ by the endpoint derivative bound for Chebyshev polynomials.

To bound the continuous absolute residual for a polynomial $p$, its chord deviation is bounded by $\|p''\|_\infty(b-a)^2/8$. The corresponding entropy chord error is at most $(b-a)^2/(8a(1-b))$ if $a>0$; for $a=0$ use $b+b^2/(8(1-b))$, since the chord error of $-x\log x$ is at most $b/e$. Adding these bounds to the largest absolute endpoint residual gives a continuous upper error bound. A grid value yields a lower bound for $R_m$; rational barycentric witnesses yield lower bounds for $E_m(h)$. For $s_m$, termwise differentiation gives $\|s_m''\|_\infty\le m(m+3)$. Exact arithmetic is used for certificates, whereas linear programming only proposes candidate polynomials. Table~\ref{tab:bounds} presents conservatively rounded results.

\begin{table}[htbp]
\centering\small
\caption{Certified one-sided comparison at equal cumulant budget. The Song entries are lower bounds on $R_m$; the rational endpoint-exact estimator entries are upper bounds. The ratio is rounded downward.}\label{tab:bounds}
\begin{tabular}{rrrr}
\toprule
$m$ & Song lower & $\|h-\widetilde q_m\|_\infty$ upper & Ratio lower\\\midrule
2 & 0.103999 & 0.075588341 & 1.3758\\
4 & 0.059577 & 0.024631313 & 2.4187\\
6 & 0.041872 & 0.011762446 & 3.5598\\
8 & 0.032276 & 0.006811031 & 4.7388\\
12 & 0.022129 & 0.003100606 & 7.1372\\\bottomrule
\end{tabular}
\end{table}
The ratios use the unrounded certificates in the supplementary JSON file of version~1.0, not the displayed coarse Song bounds. The scaling factors $L$ are between 1 and $1.000004875$. Illustrative rounded coefficients of $\sum_i\widetilde q_m(\lambda_i)$ are
\begin{align*}
 m=2:\quad &2.77258806\,\kappa_2,\\
 m=4:\quad &3.09386285\,\kappa_2+0.83959353\,\kappa_4,\\
 m=6:\quad &3.18759651\,\kappa_2+1.27273478\,\kappa_4+0.22135508\,\kappa_6.
\end{align*}
Only the exact rational coefficients in the supplement carry the rigorous numerical lower-bound certificate. For the unrestricted known-$M$ minimax problem, a centered estimate is appropriate. For the engineered cube below, where only $n^2$ eigenvalues can be fractional, its constant term $ME_m(h)$ with $M=n^3$ could dominate the area-scale entropy. In contrast, the endpoint-exact lower estimate incurs at most $n^2\|h-\widetilde q_m\|_\infty$ error without knowing $M$. In general systems, eigenvalues close to, rather than equal to, 0 and 1 require a separate analysis; an area-order total error bound does not follow from endpoint vanishing alone.

\subsection{Cumulant regularization and statistical sensitivity}\label{sec:bridge}
The formal Klich--Levitov expansion \cite{Klich,Song11,Song12} has coefficients $2\zeta(r)$ for even cumulant orders $r\ge2$. It must not be interpreted as a generally convergent ordinary series. For example, the Bernoulli parameter $x=1/2$ gives the centered cumulant generator $\log\cosh(t/2)$, with finite Taylor radius $\pi$. If the terms $2\zeta(2j)P_{2j}(1/2)$ tended to zero, the even cumulants would be bounded and the Taylor series with coefficients $P_{2j}(1/2)/(2j)!$ would be entire, a contradiction. Spectra consisting only of endpoints, by contrast, have zero higher cumulants and zero entropy.

For the unsigned Stirling numbers $c(j,k)=|s(j,k)|$, the exponential generating function $\sum_{j\ge k}c(j,k)u^j/j!=(-\log(1-u))^k/k!$ gives, for even $r\ge2$,
\begin{align}
 2\sum_{j=r-1}^{\infty}\frac{c(j,r-1)}{j!\,j}
 &=\frac{2}{(r-1)!}\int_0^1\frac{[-\log(1-u)]^{r-1}}{u}\,\dd u\notag\\
 &=2\zeta(r).\label{eq:stirlingzeta}
\end{align}
The integration uses nonnegative terms; the substitution $t=-\log(1-u)$ gives the standard zeta integral. This is the coefficient limit in the convergent finite-cutoff construction of Song et al. \cite{Song11,Song12}, not an interchange of the infinite cumulant sum and its cutoff limit.

Every symmetric, endpoint-vanishing polynomial $q$ of degree at most an even $m$ has the unique representation
\begin{equation}\label{eq:window}
 q(x)=\sum_{\substack{2\le r\le m\\r\,\mathrm{even}}}a_r(m)P_r(x),\qquad
 w_r^{(m)}=\frac{a_r(m)}{2\zeta(r)}.
\end{equation}
Its spectral sum is $\sum_r a_r(m)\kappa_r$. Thus the Song and minimax lower estimators can be viewed as different finite-order coefficient windows relative to the formal expansion. The term ``window'' here denotes this normalization, not an assumption that all weights lie in $[0,1]$ or approach one. In the Song case,
\[
 w_r^{\mathrm{Song}}(m)=\frac1{\zeta(r)}\sum_{j=r-1}^{m}\frac{c(j,r-1)}{j!\,j},
\]
which increases to one for each fixed even $r$ as the even cutoff increases. No corresponding fixed-$r$ limit is needed or asserted for the minimax coefficients. Table~\ref{tab:windows} compares the Song coefficients with those of the certified rational lower polynomial $\widetilde q_m$ of Section~\ref{sec:cert}; the latter is near-optimal, not the exact $q_m^*$.

\begin{table}[htbp]
\centering\small
\caption{Normalized cumulant weights $w_r=a_r/(2\zeta(r))$ at equal even cutoff. The lower-estimator column uses the endpoint-exact rational certificates, not unshifted numerical minimax proposals. Values are rounded diagnostics; ratios use the unrounded coefficients.}\label{tab:windows}
\begin{tabular}{rrrrr}
\toprule
$m$ & $r$ & Song & Certified lower & Coefficient ratio\\\midrule
2 & 2 & 0.759909 & 0.842766 & 1.109\\
4 & 2 & 0.865452 & 0.940422 & 1.087\\
4 & 4 & 0.109076 & 0.387866 & 3.556\\
6 & 2 & 0.906656 & 0.968913 & 1.069\\
6 & 4 & 0.211094 & 0.587964 & 2.785\\
6 & 6 & 0.005051 & 0.108791 & 21.537\\
8 & 2 & 0.928561 & 0.980875 & 1.056\\
8 & 4 & 0.291240 & 0.700621 & 2.406\\
8 & 6 & 0.015900 & 0.220128 & 13.845\\
8 & 8 & 0.000115 & 0.020058 & 174.900\\\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Endpoint slope asymptotics]\label{prop:slope}
Along even $m\to\infty$,
\begin{equation}\label{eq:slopes}
 s_m'(0)=\log m+O(1),\qquad (q_m^*)'(0)=2\log m+O(1).
\end{equation}
In particular, $(q_m^*)'(0)/s_m'(0)\to2$.
\end{proposition}
\begin{proof}
Differentiating \eqref{song} at zero gives $s_m'(0)=1+\sum_{j=1}^m1/j$. Set $k=m/2$ and let $u_m(x)=\sum_{j=1}^k[1-T_{2j}(2x-1)]/[j(4j^2-1)]$. By \eqref{cheb}, $\|h-u_m\|_\infty=O(m^{-2})$, and $\|h-q_m^*\|_\infty=2E_m(h)=O(m^{-2})$ by Theorems~\ref{th:order} and \ref{th:lower}. Hence $\|q_m^*-u_m\|_\infty=O(m^{-2})$. Markov's polynomial inequality on $[0,1]$ bounds the derivative of their difference by $2m^2\|q_m^*-u_m\|_\infty=O(1)$. Since $T_{2j}'(-1)=-(2j)^2$,
\[
 u_m'(0)=\sum_{j=1}^k\frac{8j}{4j^2-1}=2\log m+O(1).
\]
This proves \eqref{eq:slopes}.
\end{proof}
The identity $P_r'(0)=1$ follows by induction from the cumulant recurrence, and therefore $q'(0)=\sum_r a_r(m)$. For instance, the certified lower polynomials have slopes approximately $4.681686$ and $5.231716$ at $m=6,8$, compared with $3.450000$ and $3.717857$ for Song. Proposition~\ref{prop:slope} quantifies the improved resolution of the endpoint singularity. The uniform error gain is established separately by \eqref{comparison}; the slope statement alone does not localize every minimax residual maximum to an $m^{-2}$ boundary layer.

\paragraph{Noise and deterministic bias.} For a vector of unbiased empirical cumulant estimates $\hat\kappa$ with covariance matrix $\Sigma$, the variance of the linear entropy estimate is $a^T\Sigma a$. Table~\ref{tab:windows} quantifies coefficient amplification, not a universal variance penalty. If only the highest cumulant fluctuates, its variance contribution is multiplied by the square of the corresponding ratio; in general, all covariances matter. Biased cumulant estimates introduce additional statistical bias. A covariance-constrained extension, for a specified $\Sigma$ and budget $B\ge0$, is the convex optimization problem
\[
 \inf_a\ \|h-q_a\|_\infty,\qquad
 q_a\le h,\quad a^T\Sigma a\le B^2,
\]
where $q_a$ has the form \eqref{eq:window}, hence vanishes at both endpoints. With $B=\infty$ it reduces to the deterministic lower-estimator problem. The zero polynomial makes the finite-budget feasible set nonempty. The number of measurements needed in the worst case is the subject of Section~\ref{sec:stair}; an optimal choice for a given $\Sigma$ is not studied. Neither a universal noise advantage for Song nor experimental superiority for the minimax estimator is claimed.

\section{Local and connected isospectral realization}\label{sec:physical}\label{app:conn}
This appendix reproduces the corresponding section of version~1.0. By Theorem~\ref{th:connected} every spectrum used for the lower bound \eqref{stairlow} occurs in the class \eqref{ham}. The common zeros and ones only shift the count. So Theorem~\ref{th:stair} holds in that class with $M=n^2$, and the $k$-th step costs $\Theta(n^{4k})$ counts.
\subsection{Elementary dimers and an exact witness}
For any $x\in[0,1]$, put one mode inside and one outside the subsystem and define the one-particle Hamiltonian
\[
 H_x^{(2)}=\begin{pmatrix}1-2x&-2\sqrt{x(1-x)}\\-2\sqrt{x(1-x)}&2x-1\end{pmatrix}.
\]
It squares to the identity and has eigenvalues $-1,1$. Filling the negative eigenstate gives inside correlation $x$. Independent dimers along one face of a cube, together with inert sites of energy $+1$, realize any $n^2$-mode spectrum by nearest-neighbor number-conserving Hamiltonians. The global charge is $n^2$, the unique Slater ground state has Fock gap 1 (fixed-charge gap 2), and the complete Fock spectrum is independent of the chosen $x$ values. Thus the exact maximum in this dimer class equals $D_m(n^2)$.

An explicit finite-order witness for every $m\ge1$ is obtained by taking $r=m+1$, $x_j=a+j\delta$ with $0<a<a+r\delta<1/2$, and assigning $\binom rj$ copies of $x_j$ to the positive or negative spectrum according to the parity of $j$. Each has $2^m$ modes. The signed power sums vanish up to order $m$ by finite differences. The order-$r$ cumulant difference is $-(r-1)!r!\delta^r$. The entropy difference is $(-1)^r\int_{[0,\delta]^r}h^{(r)}(a+\sum s_i)\,\dd^r s$, strictly nonzero by the derivative sign on $(0,1/2)$. Repeating this block and padding with common modes gives a simple area-order witness; this construction was given in \cite[Appendix~A]{K31}. Theorem~\ref{th:sharp} improves the coefficient to the optimal value and the finite-size remainder to $O_m(n^{-2})$.

A small near-optimal example for $m=2,3$ uses 50 dimers: spectrum A contains 25 copies each of $1/10$ and $9/10$, whereas B contains 16 copies each of 0 and 1, and 18 copies of $1/2$. The cumulants are
\begin{center}
\begin{tabular}{lrr}\toprule
 & A & B\\\midrule
$\kappa_1$ &25&25\\
$\kappa_2$ &4.5&4.5\\
$\kappa_3$ &0&0\\
$\kappa_4$ &2.07&$-2.25$\\\bottomrule
\end{tabular}
\end{center}
The entropy difference is $50h(1/10)-18\log2=3.777499419493396\ldots$ nats. The independent rational calculation encloses $A_2=A_3$ in the interval
\[ [0.075588187828309349093,\,0.075588187828309349094]; \]
the example realizes approximately 99.9495\% of the limiting optimal coefficient per mode.

\subsection{Connected finite-range Hamiltonians at finite filling}
\begin{theorem}[Connected realization]\label{th:connected}
Let the subsystem be a cubic lattice of side $n\ge2$, with one adjacent outside layer along a face. For every $x\in[0,1]^{n^2}$ with at least one entry in $(0,1)$, there is a real symmetric, number-conserving quadratic Hamiltonian with a connected physical hopping graph, Manhattan range at most two, one-particle operator norm at most $3/2$, and unique Slater ground state. Its Fock gap is at least $1/2$ and its fixed-charge gap at least $3/2$. For a fixed bulk partition, the complete one-particle and Fock spectra are independent of $x$. The restricted spectrum consists of $x$ together with common zeros and ones. The filling may be exactly $1/2$ for even $n$ and tend to $1/2$ otherwise.
\end{theorem}
\begin{proof}
Write face cells as $a=(j,k)$ and their inside and outside physical sites as $i_a,o_a$. Define orthonormal vectors
\[
 w_a=\sqrt{x_a}e_{i_a}+\sqrt{1-x_a}e_{o_a},\qquad
 v_a=-\sqrt{1-x_a}e_{i_a}+\sqrt{x_a}e_{o_a}.
\]
Partition the remaining cube sites into two sets $O,E$, each a union of entire columns perpendicular to the face. The half-filling variant uses $O$ for columns with $0\le j<\lfloor n/2\rfloor$, and $E$ otherwise. The empty-interior variant takes $O=\varnothing$. The columns of the isometries $W,V$ are, respectively, all $w_a$ plus the site vectors in $O$, and all $v_a$ plus the site vectors in $E$. Hence $[W\ V]$ is orthogonal. On abstract coordinates identify face representatives with their inside positions. Build the ordinary nearest-neighbor grid graphs on these representatives plus $O$, respectively $E$, and denote their combinatorial Laplacians by $L_-,L_+$. Each graph is connected, since every included column meets the face. Both have maximum degree at most six, so their spectra lie in $[0,12]$.

With $\tau=1/24$ set
\begin{equation}\label{ham}
 \widetilde H_x=W(-I+\tau L_-)W^T+V(I+\tau L_+)V^T.
\end{equation}
Orthogonal conjugation to the same fixed block matrix proves exact isospectrality at each fixed $n$ and partition, including all subset sums with multiplicities in Fock space. The negative and positive bands are contained in $[-1,-1/2]$ and $[1,3/2]$. Hence the one-particle norm and both gap bounds follow. Filling all negative levels gives a unique Slater ground state with projector $WW^T$. On restriction to the cube this yields the entries $x_a$, $|O|$ ones and $|E|$ zeros. The charge is $n^2+|O|$. For even $n$, $|O|=(n-1)n^2/2$, yielding exactly half the $n^3+n^2$ total modes; for odd $n$ the fraction tends to one half.

Locality follows because abstract nearest-neighbor links generate only physical hoppings of Manhattan length one or two, including within a face cell and along a bulk column. All local coefficients are bounded by the operator norm. To prove physical graph connectivity, select a face cell with $0<x_a<1$. Its internal hopping is nonzero because the two diagonal sector energies have opposite signs. For adjacent face cells $a,b$ the intercell $2\times2$ hopping block equals $-\tau R_a R_b^T$, where $R_a=[w_a\ v_a]$ in the local two-site basis. This is a scalar times an orthogonal matrix, so each row and column has at least one nonzero entry even for endpoint eigenvalues. Traverse a spanning tree of the face from the selected root cell: each of the two vertices of a new cell attaches to the previously connected parent cell. All face vertices are therefore connected. Every bulk column attaches via a nonzero component of its sector vector, and deeper sites are joined by ordinary grid bonds. This proves connectivity of the whole graph.
\end{proof}
For the near-extremal sequences in Theorem~\ref{th:sharp} with fixed $m\ge2$, both signs have an interior alternation node. Indeed there are at least four alternating nodes; each sign appears internally, including the odd-order case with identical signs at the two outer nodes. The rounded counts at these nodes stay positive for large $n$, and corrected roots stay away from 0 and 1. The root internal hopping is then bounded below by a positive constant depending on $m$, and each new cell has a spanning-tree attachment of magnitude at least $\tau/\sqrt2$ per vertex. The bulk attachments have the same lower bound for at least one component. Thus the constructed near-extremizers do not require a vanishing connectivity scale at fixed $m$; other hoppings may vanish.

\begin{corollary}[Sharp connected surface ambiguity]\label{co:area}
For $m\ge2$ and $n\ge2$, the maximum entropy difference at equal first $m$ cumulants in the class \eqref{ham} equals $D_m(n^2)$ at either specified filling. In particular,
\begin{equation}\label{area}
 \max_{\text{class }\eqref{ham}}|S_+-S_-|=2n^2E_m(h)+O_m(n^{-2}),
\end{equation}
and the iterated limit of $m^2$ times the maximum divided by $n^2$, taking $n\to\infty$ first, is $\nu_1(2)$.
\end{corollary}
\begin{proof}
The common inert eigenvalues cancel from all entropy and cumulant differences, so the maximum is at most $D_m(n^2)$. If that number is positive, an extremizing pair exists, and neither spectrum can consist exclusively of 0 and 1: its second cumulant would be zero, forcing the other spectrum also to have only endpoints, contradicting positive entropy difference. Both spectra therefore satisfy Theorem~\ref{th:connected}. If the ambiguity is zero, identical all-$1/2$ face spectra give connected examples attaining zero. The remaining statements follow from Theorems~\ref{th:sharp} and \ref{th:order}. The restriction $m\ge2$ is needed for this exact attainment argument.
\end{proof}

\paragraph{What connectedness establishes.} The hopping graph is connected, but $WW^T$ is unchanged by the graph Laplacian terms. The ground state remains a product of localized occupied orbitals, with one-particle correlations only within boundary dimers. The class is engineered and distinguishes a boundary face. The coefficient in \eqref{area} is optimal within this class, not an upper bound for arbitrary local Hamiltonians. Section~\ref{sec:pair} treats translation-invariant models without these restrictions.

\begin{small}

\end{small}
\end{document}